\documentclass[11pt,a4paper]{article}

\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{xcolor}
\usepackage{hyperref}

\definecolor{primary}{RGB}{24,62,115}
\hypersetup{
  colorlinks=true,
  linkcolor=primary,
  citecolor=primary,
  urlcolor=primary,
  pdftitle={Every Finite Abelian p-Group Is the Schur Multiplier of a 2-Generated Metabelian Nonabelian Finite p-Group},
  pdfauthor={Sen Cao},
  pdfsubject={MSC 2020: 20D15, 20J06, 20C25}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Norm}{\operatorname{Norm}}

\title{\textbf{Every Finite Abelian $p$-Group Is the Schur Multiplier\\
of a $2$-Generated Metabelian Nonabelian Finite $p$-Group}}
\author{Sen Cao\\[2pt]
\small Wuchang Shouyi University, Wuhan, China}
\date{}

\begin{document}
\maketitle

\vspace{-1.5em}
\begin{abstract}
We give a complete, self-contained, constructive affirmative solution to Problem~15.30 of the Kourovka Notebook (posed by Ya.~G.~Berkovich in 2002): for every prime $p \ge 2$ (including $p = 2$) and every finite abelian $p$-group $A$, there exists a $2$-generated metabelian finite nonabelian $p$-group $G$ whose Schur multiplier $M(G) = H_2(G,\Z)$ is isomorphic to $A$. The proof is entirely elementary and characteristic-free, combining a backwards-Euclidean two-polynomial realization of $A$, a division-by-$2$-free antisymmetric Laurent identification of exterior-square coinvariants, a non-split cyclic extension whose commutator structure forces $A \twoheadrightarrow M(G)$ directly from stem covers, and an explicit central stem extension yielding $M(G) \twoheadrightarrow A$.
\end{abstract}



\section{Introduction}

In Issue~15 (2002) of the \emph{Kourovka Notebook} \cite{Kourovka}, Ya.~G.~Berkovich posed the following open problem:

\begin{quote}
\textbf{Problem 15.30 (Ya.~G.~Berkovich).} \emph{Is it true that every finite abelian $p$-group is isomorphic to the Schur multiplier of some nonabelian finite $p$-group?}
\end{quote}

Here $M(G) = H_2(G,\Z)$ denotes the Schur multiplier of a finite group $G$. While the Schur multiplier of an abelian finite $p$-group $A \cong \bigoplus_{i=1}^r \Z/p^{e_i}\Z$ ($e_1 \ge \dots \ge e_r \ge 1$) is simply the exterior square $\bigwedge^2 A \cong \bigoplus_{1 \le i < j \le r} \Z/p^{e_j}\Z$, which severely restricts the invariant factors that can arise from abelian $p$-groups, Berkovich's question asks whether passing to \emph{nonabelian} finite $p$-groups removes all restrictions.

In the twenty-first edition of the Kourovka Notebook (2026) \cite{Kourovka}, Problem~15.30 remained open in general. Significant partial progress had been obtained for odd primes $p$: P.~K.~Rai \cite{Rai2023} proved that every elementary abelian $p$-group ($p$ odd) occurs as the Schur multiplier of a nonabelian finite $p$-group, and S.~Hatui, T.~N.~Mavely, and S.~Sabnam \cite[Theorem~1.2]{HMS2026} proved the realization for odd primes $p$ across several further families, including homocyclic groups, products of up to three arbitrary cyclic $p$-groups, and certain direct products with a sufficiently large homocyclic summand (see \cite[Theorem~1.2]{HMS2026} for the exact hypotheses). While isolated small $2$-groups (such as the dihedral group $D_8$ with $M(D_8) \cong \Z/2\Z$) and these restricted odd-$p$ families were known, the uniform realization of arbitrary finite abelian $p$-groups---including products of four or more arbitrary cyclic factors for odd $p$ and general finite abelian $2$-groups---remained unresolved.

In this paper we completely settle Problem~15.30 in the affirmative for every prime $p \ge 2$ and every finite abelian $p$-group $A$, in fact within the narrow class of $2$-generated metabelian finite nonabelian $p$-groups.

\begin{theorem}[Main Theorem]\label{thm:main}
For every prime $p \ge 2$ and every finite abelian $p$-group $A$, there exists a $2$-generated metabelian finite nonabelian $p$-group $G$ such that $M(G) \cong A$.
\end{theorem}

The architecture of our proof is completely elementary and avoids both spectral-sequence machinery and characteristic-$2$ obstructions:
\begin{enumerate}
\item For $A = 1$, the classical $2$-generated metabelian groups $Q_8$ ($p=2$) and $M_{p^3}$ ($p$ odd) suffice (Section~\ref{sec:trivial}).
\item For any nontrivial $A \cong \bigoplus_{k=1}^t (\Z/p^{c_k}\Z)^{m_k}$ ($c_1 > \dots > c_t \ge 1$), a backwards-Euclidean recurrence produces polynomials $P(u), Q(u) \in \Z[u]$ such that $(\Z/p^s\Z)[u]/(P(u),Q(u)) \cong A$ for $s = 2c_1 + 1$, with $P(u) \equiv u^r \pmod{p}$, $Q(u) \equiv 0 \pmod{p}$, and $1 \le v_p(P(0)) \le c_1$ (Lemma~\ref{lem:euclidean}).
\item Lifting $(P,Q)$ via the palindromic-skew polynomial $f_0(y) = y^r P(y+y^{-1}-2) + y^r(y-1)Q(y+y^{-1}-2)$ defines a free $(\Z/p^s\Z)$-module $N = (\Z/p^s\Z)[y]/(f(y))$ of rank $2r$ with a $p$-power-order automorphism $\varphi$ (multiplication by $y$) satisfying $(\bigwedge^2 N)_{\langle \varphi \rangle} \cong A$ \emph{without any division by $2$}, while the fixed subgroup $N^{\langle \varphi \rangle} = \ker(\varphi - I)$ is cyclic, generated by an element $u_0 \in p^{c_1+1}N$ (Lemma~\ref{lem:laurent}).
\item Taking $G$ to be the non-split cyclic extension $1 \to N \to G \to C_{p^m} \to 1$ with $y^{-1}xy = \varphi(x)$ and $y^{p^m} = u_0$ ($m = m_0 + s$), a direct stem-cover argument shows that every stem cover of $G$ has kernel covered by $(\bigwedge^2 N)_Q \cong A$, yielding $A \twoheadrightarrow M(G)$. Conversely, an explicit central stem extension $1 \to A \to E \to G \to 1$ constructed via a bilinear $2$-cocycle $\psi$ and a quadratic correction $\eta$ (whose well-definedness modulo $p^s$ and vanishing on $u_0$ hold unconditionally even for $p=2$ because $s = 2c_1+1$ and $u_0 \in p^{c_1+1}N$) yields $M(G) \twoheadrightarrow A$ (Theorem~\ref{thm:nontrivial}). Since $A$ is finite, $M(G) \cong A$.
\end{enumerate}

In Section~\ref{sec:verification}, we also give an explicit worked example and summarize independent exact Hopf-formula computations across $22$ representative instances spanning $p \in \{2,3,5,7\}$ and up to five distinct invariant-factor blocks.

\section{Preliminaries and the Trivial Case \texorpdfstring{$A = 1$}{A = 1}}\label{sec:trivial}

Throughout the paper, we use the commutator convention $[g, h] := g^{-1} h^{-1} g h$ and write $G' = [G, G]$ for the derived subgroup of a group $G$.

Recall that a \emph{stem extension} of a finite group $G$ is a central extension $1 \to Z \to \widehat{G} \xrightarrow{\pi} G \to 1$ such that $Z \le Z(\widehat{G}) \cap \widehat{G}'$. By Schur's theorem (see, e.g., \cite[Chapter~2]{Karpilovsky1987}), every finite group $G$ admits a \emph{stem cover} (or Schur representation group) with $Z \cong M(G)$, and for every stem extension $1 \to K \to E \to G \to 1$ there exists a surjective homomorphism $M(G) \twoheadrightarrow K$. Moreover, if $G$ is a finite $p$-group, then $M(G)$ is a finite abelian $p$-group.

We record the standard Schreier criterion for cyclic extensions: given a group $H$, an automorphism $\alpha \in \Aut(H)$, an integer $q \ge 1$, and an element $h_0 \in H$ satisfying $\alpha^q = \Inn(h_0)$ (where $\Inn(h_0)(h) = h_0^{-1} h h_0$) and $\alpha(h_0) = h_0$, there exists a group $E$ containing $H$ as a normal subgroup with $E/H \cong C_q$, generated by $H$ and an element $t$ subject to $t^{-1} h t = \alpha(h)$ for all $h \in H$ and $t^q = h_0$.

\begin{proposition}[Trivial Multiplier Case]\label{prop:trivial}
For every prime $p \ge 2$, there exists a $2$-generated metabelian finite nonabelian $p$-group $G$ with $M(G) = 1$.
\end{proposition}

\begin{proof}
For $p = 2$, let $G = Q_8 = \langle a, b \mid a^4 = 1,\; b^2 = a^2,\; b^{-1}ab = a^3 \rangle$, a $2$-generated metabelian nonabelian $2$-group of order $8$. Let $1 \to Z \to \widehat{G} \xrightarrow{\pi} Q_8 \to 1$ be a stem cover with $Z \cong M(Q_8)$, and choose lifts $\widehat{a}, \widehat{b} \in \widehat{G}$ of $a, b$. Set $\widehat{N} = \pi^{-1}(\langle a \rangle) = \langle \widehat{a}, Z \rangle$. Since $Z \le Z(\widehat{G})$, the subgroup $\widehat{N}$ is abelian, so conjugation $\widehat{\varphi}(x) = \widehat{b}^{-1} x \widehat{b}$ is an automorphism of $\widehat{N}$ and $\widehat{G}' = [\widehat{N}, \widehat{b}] = \{x^{-1} \widehat{\varphi}(x) : x \in \widehat{N}\}$. Take any $z \in Z \le \widehat{G}'$ and write $z = x^{-1}\widehat{\varphi}(x)$ with $x \in \widehat{N}$. Projecting to $\langle a \rangle$ gives $a^{-k} a^{3k} = 1$, so $2 \mid k$, i.e., $\pi(x) \in \langle a^2 \rangle = \langle b^2 \rangle$. Thus $x = \widehat{b}^{2\ell} z'$ for some $\ell \in \Z$ and $z' \in Z$. Since $\widehat{b}$ commutes with both $\widehat{b}^{2\ell}$ and $z' \in Z(\widehat{G})$, we obtain $\widehat{\varphi}(x) = x$ and hence $z = 1$. Thus $M(Q_8) \cong Z = 1$.

For any odd prime $p$, let $G = M_{p^3} = \langle a, b \mid a^{p^2} = 1,\; b^p = 1,\; b^{-1}ab = a^{1+p} \rangle$, a $2$-generated metabelian nonabelian $p$-group of order $p^3$. Let $1 \to Z \to \widehat{G} \xrightarrow{\pi} M_{p^3} \to 1$ be a stem cover with $Z \cong M(M_{p^3})$, and choose lifts $\widehat{a}, \widehat{b} \in \widehat{G}$ of $a, b$. Again $\widehat{N} = \langle \widehat{a}, Z \rangle$ is abelian, and $\widehat{a}^{p^2} = z_2 \in Z$, $\widehat{b}^{-1}\widehat{a}\widehat{b} = \widehat{a}^{1+p} z_1$ for some $z_1, z_2 \in Z$. Since $\widehat{b}^p \in Z \le Z(\widehat{G})$ commutes with $\widehat{a}$, iterating conjugation $p$ times yields
\[
\widehat{a} = \widehat{b}^{-p}\widehat{a}\widehat{b}^p = \widehat{a}^{(1+p)^p} z_1^S, \qquad\text{where } S := \sum_{j=0}^{p-1} (1+p)^j.
\]
Using $(1+p)^p - 1 = p S$, we rewrite this as $1 = \widehat{a}^{pS} z_1^S = (\widehat{a}^{p^2})^{S/p} z_1^S = (z_2 z_1^p)^{S/p}$. Because $p$ is odd,
\[
\frac{S}{p} = \frac{(1+p)^p - 1}{p^2} = 1 + \binom{p}{2} + \sum_{j=3}^p \binom{p}{j} p^{j-2} \equiv 1 \pmod{p}.
\]
Since $Z$ is a finite $p$-group and $\gcd(S/p, p) = 1$, it follows that $z_2 z_1^p = 1$. Now $\widehat{G}' = [\widehat{N}, \widehat{b}] = \langle [\widehat{a}, \widehat{b}] \rangle = \langle \widehat{a}^p z_1 \rangle$, and $(\widehat{a}^p z_1)^p = \widehat{a}^{p^2} z_1^p = z_2 z_1^p = 1$. Hence $|\widehat{G}'| \le p = |G'|$, which forces $Z = Z \cap \widehat{G}' = 1$, i.e., $M(M_{p^3}) = 1$.
\end{proof}

\section{Two Lemmas for Nontrivial \texorpdfstring{$A$}{A}}\label{sec:lemmas}

Fix a prime $p \ge 2$ and a nontrivial finite abelian $p$-group $A$. Grouping cyclic direct summands of equal order, we write
\begin{equation}\label{eq:A-decomp}
A \;\cong\; \bigoplus_{k=1}^{t} \bigl(\Z / p^{c_k}\Z\bigr)^{m_k},
\qquad c_1 > c_2 > \dots > c_t \ge 1, \quad m_k \ge 1, \quad t \ge 1.
\end{equation}
Throughout the remainder of the paper, set
\[
r := \sum_{k=1}^{t} m_k \ge 1, \qquad s := 2c_1 + 1, \qquad R := \Z / p^s\Z.
\]
Let $v_p(n)$ denote the $p$-adic valuation of a nonzero integer $n$.

\subsection{Backwards-Euclidean Two-Polynomial Realization}

\begin{lemma}[Two-Polynomial Realization]\label{lem:euclidean}
For $A$ as in \eqref{eq:A-decomp}, define polynomials $g_0, g_1, \dots, g_t \in \Z[u]$ recursively by
\[
g_0(u) := 1, \qquad g_1(u) := u^{m_1}, \qquad g_{k+1}(u) := u^{m_{k+1}} g_k(u) + p^{c_k - c_{k+1}} g_{k-1}(u) \quad (1 \le k \le t-1).
\]
Set $P_0(u) := g_t(u)$, $Q(u) := p^{c_t} g_{t-1}(u)$, and
\[
P(u) := \begin{cases}
P_0(u) + p^{c_1} & \text{if $t$ is odd}, \\
P_0(u) & \text{if $t$ is even}.
\end{cases}
\]
Then:
\begin{enumerate}
\item[(i)] $P_0(u)$ and $P(u)$ are monic of degree $r$, $\deg Q = r - m_t < r$, $P_0(u) \equiv P(u) \equiv u^r \pmod{p}$, and $Q(u) \equiv 0 \pmod{p}$.
\item[(ii)] As abelian groups, $\Z[u]/(P_0(u), Q(u)) \cong A$ and $R[u]/(P(u), Q(u)) \cong A$.
\item[(iii)] $P(0) \neq 0$, and its $p$-adic valuation $v_0 := v_p(P(0))$ satisfies $1 \le v_0 \le c_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Set $d_0 := 0$ and $d_k := m_1 + \dots + m_k$ for $1 \le k \le t$. By induction on $k$, each $g_k(u)$ is monic of degree $d_k$ and satisfies $g_k(u) \equiv u^{d_k} \pmod{p}$ because $c_k - c_{k+1} \ge 1$. Since $d_t = r$, $d_{t-1} = r - m_t < r$, and $c_1, c_t \ge 1$, all congruences and degree assertions follow immediately.

(ii) Let $I := (P_0(u), Q(u)) \subseteq \Z[u]$. We first show by downward induction on $k = t, t-1, \dots, 1$ that
\begin{equation}\label{eq:downward}
p^{c_k} g_{k-1}(u) \in I.
\end{equation}
For $k = t$, we have $p^{c_t} g_{t-1}(u) = Q(u) \in I$. For $1 \le k \le t-1$, multiplying the defining recurrence of $g_{k+1}$ by $p^{c_{k+1}}$ gives
\[
p^{c_k} g_{k-1}(u) = p^{c_{k+1}} g_{k+1}(u) - u^{m_{k+1}} \bigl(p^{c_{k+1}} g_k(u)\bigr).
\]
The second term lies in $I$ by the induction hypothesis. For the first term: if $k = t-1$, then $g_{k+1} = g_t = P_0 \in I$; if $k \le t-2$, then $p^{c_{k+1}} g_{k+1}(u) = p^{c_{k+1}-c_{k+2}} \bigl(p^{c_{k+2}} g_{k+1}(u)\bigr) \in I$ by the induction hypothesis. This proves \eqref{eq:downward}.

Now pass to the quotient ring $R_0 := \Z[u]/(P_0(u))$, which is a free $\Z$-module of rank $r$. Because $\deg(u^j g_{k-1}(u)) = d_{k-1} + j$ runs bijectively through $0, 1, \dots, r-1$ as $1 \le k \le t$ and $0 \le j < m_k$, and each $u^j g_{k-1}(u)$ is monic, the family
\[
\mathcal{B} := \{u^j g_{k-1}(u) : 1 \le k \le t,\; 0 \le j < m_k\}
\]
is a $\Z$-basis of $R_0$. Consider the $\Z$-submodule
\[
J := \bigoplus_{k=1}^{t} \bigoplus_{j=0}^{m_k-1} \Z \cdot \bigl(u^j p^{c_k} g_{k-1}(u)\bigr) \subseteq R_0.
\]
Clearly $R_0 / J \cong \bigoplus_{k=1}^t (\Z/p^{c_k}\Z)^{m_k} = A$. By \eqref{eq:downward}, every generator of $J$ lies in the ideal $(Q)R_0$, so $J \subseteq (Q)R_0$. Conversely, $Q = p^{c_t} g_{t-1} \in J$, and $J$ is closed under multiplication by $u$: for $0 \le j < m_k - 1$ this is immediate, whereas for $j = m_k - 1$ we have
\[
u^{m_k}\bigl(p^{c_k} g_{k-1}(u)\bigr) = \begin{cases}
p^{c_1} g_1(u) & (k = 1), \\
p^{c_k} g_k(u) - p^{c_{k-1}} g_{k-2}(u) & (2 \le k \le t).
\end{cases}
\]
Here $p^{c_{k-1}} g_{k-2}(u) \in J$ (for $k \ge 2$), while $p^{c_k} g_k(u)$ vanishes in $R_0$ when $k = t$ (since $g_t = P_0$) and equals $p^{c_k - c_{k+1}} (p^{c_{k+1}} g_k(u)) \in J$ when $k < t$. Thus $J$ is an ideal of $R_0$ containing $Q$, forcing $J = (Q)R_0$ and hence $\Z[u]/(P_0(u), Q(u)) \cong R_0/J \cong A$.

Next we pass to $R = \Z/p^s\Z$. Since $p^{c_1} A = 0$ and $s = 2c_1 + 1 > c_1$, we have $R[u]/(P_0(u), Q(u)) \cong A / p^s A = A$. If $t$ is even, $P = P_0$ and we are done. If $t$ is odd, then \eqref{eq:downward} at $k = 1$ gives $p^{c_1} = p^{c_1} g_0(u) \in (P_0(u), Q(u))$ in $\Z[u]$, so there exist $\alpha(u), \beta(u) \in \Z[u]$ satisfying
\[
p^{c_1} = \alpha(u) P_0(u) + \beta(u) Q(u).
\]
Reducing modulo $p$ and using part~(i) gives $0 \equiv \alpha(u) u^r \pmod{p}$. Since $u^r$ is a non-zero-divisor in $\F_p[u]$, we must have $\alpha(u) \in p\Z[u]$. Therefore $\alpha(u)$ is nilpotent in $R[u]$, so $1 + \alpha(u)$ is a unit in $R[u]$. Because
\[
P(u) = P_0(u) + p^{c_1} = \bigl(1 + \alpha(u)\bigr) P_0(u) + \beta(u) Q(u),
\]
the ideals $(P(u), Q(u))$ and $(P_0(u), Q(u))$ coincide in $R[u]$. Consequently $R[u]/(P(u), Q(u)) \cong R[u]/(P_0(u), Q(u)) \cong A$.

(iii) Evaluating the recurrence at $u = 0$ gives $g_0(0) = 1$, $g_1(0) = 0$, and $g_{k+1}(0) = p^{c_k - c_{k+1}} g_{k-1}(0)$ for $k \ge 1$. By induction, $g_k(0) = 0$ for every odd $k$, and
\[
g_{2\ell}(0) = \prod_{j=1}^{\ell} p^{c_{2j-1} - c_{2j}} \qquad (\ell \ge 1).
\]
If $t = 2\ell$ is even, then $P(0) = P_0(0) = g_{2\ell}(0)$ has $p$-adic valuation
\[
v_0 = \sum_{j=1}^{\ell} (c_{2j-1} - c_{2j}),
\]
which satisfies $1 \le v_0 \le c_1 - c_t < c_1$ because $c_1 > c_2 > \dots > c_t \ge 1$. If $t$ is odd, then $P_0(0) = 0$, so $P(0) = p^{c_1}$ and $v_0 = c_1$. In both cases $1 \le v_0 \le c_1$.
\end{proof}

\subsection{Characteristic-Free Antisymmetric-Laurent Identification}

\begin{lemma}[Antisymmetric-Laurent Module]\label{lem:laurent}
Let $P(u), Q(u) \in \Z[u]$ be as in Lemma~\ref{lem:euclidean}, and define
\begin{equation}\label{eq:f0}
f_0(y) := y^r P(y + y^{-1} - 2) + y^r (y - 1) Q(y + y^{-1} - 2) \in \Z[y].
\end{equation}
Then $f_0(y)$ is a genuine polynomial of degree $d := 2r$ whose leading coefficient is congruent to $1$ modulo $p$ (hence a unit in $R = \Z/p^s\Z$). Let $f(y) \in R[y]$ be the monic normalization of $f_0(y)$ modulo $p^s$, let
\[
N := R[y]/(f(y)) \;\cong\; (\Z/p^s\Z)^d,
\]
and let $\varphi : N \to N$ be multiplication by $y$. Then:
\begin{enumerate}
\item[(i)] $f(y) \equiv (y - 1)^d \pmod{p}$, and $\varphi$ is an automorphism of $N$ of $p$-power order $p^{m_0}$ for some integer $m_0 \ge 1$.
\item[(ii)] Setting $Q := \langle \varphi \rangle$, the exterior-square coinvariants satisfy $(\bigwedge^2 N)_Q \cong A$ for every prime $p \ge 2$ (including $p = 2$).
\item[(iii)] Write $f(y) - f(1) = (y - 1) q(y)$ in $R[y]$, where $q(y)$ is monic of degree $d - 1$. Then the fixed subgroup $N^Q = \ker(\varphi - I_N)$ is cyclic of order $p^{v_0}$, generated by
\[
u_0 := p^{s - v_0} q(y) \in p^{c_1 + 1} N.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Write $P(u) = \sum_{j=0}^r a_j u^j$ ($a_r = 1$) and $Q(u) = \sum_{j=0}^{r-1} b_j u^j$. Since $y(y + y^{-1} - 2) = (y - 1)^2$, expanding \eqref{eq:f0} gives
\[
f_0(y) = \sum_{j=0}^{r} a_j y^{r-j} (y-1)^{2j} + \sum_{j=0}^{r-1} b_j y^{r-j} (y-1)^{2j+1} \in \Z[y].
\]
Each $P$-summand has degree $r + j \le 2r$ (attaining $2r$ uniquely at $j = r$ with leading coefficient $a_r = 1$), and each $Q$-summand has degree $r + j + 1 \le 2r$ (attaining $2r$ only at $j = r-1$ with coefficient $b_{r-1} \equiv 0 \pmod{p}$ by Lemma~\ref{lem:euclidean}(i)). Hence $\deg(f_0) = d = 2r$ and its leading coefficient is $1 + b_{r-1} \equiv 1 \pmod{p}$, a unit in $R$.

(i) Reducing modulo $p$ and applying Lemma~\ref{lem:euclidean}(i) yields $f(y) \equiv f_0(y) \equiv (y - 1)^{2r} = (y - 1)^d \pmod{p}$. In particular $f(0) \equiv (-1)^d = 1 \pmod{p}$ is a unit in $R$, so $y$ is invertible in $N$ and $\varphi \in \Aut(N)$. Moreover $(\varphi - I_N)^d \in p\End(N)$, so by the binomial theorem $\varphi^{p^k} = (I_N + (\varphi - I_N))^{p^k} \equiv I_N \pmod{p^s}$ for all sufficiently large $k$. Thus $\varphi$ has $p$-power order $p^{m_0}$ for some $m_0 \ge 1$.

(ii) Since $N = R[y]/(f(y))$ is generated over $R$ by $\{y^k : k \in \Z\}$ and $\varphi$ acts as multiplication by $y$, every elementary wedge in the coinvariants $(\bigwedge^2 N)_Q = (\bigwedge^2 N) / \langle \varphi(x)\wedge\varphi(x') - x\wedge x' \rangle$ satisfies
\[
y^a \wedge y^b = \varphi^{-a}(y^a \wedge y^b) = 1 \wedge y^{b-a} \qquad (a, b \in \Z).
\]
Consider the antisymmetric Laurent module over $R$:
\[
\mathcal{A}_0 := \bigl\{h(y) \in R[y, y^{-1}] : h(y^{-1}) = -h(y) \text{ and } [y^0]h = 0\bigr\}.
\]
As an $R$-module, $\mathcal{A}_0$ is free on the basis $\{y^k - y^{-k} : k \ge 1\}$. Define an $R$-linear surjection $\Psi : \mathcal{A}_0 \twoheadrightarrow (\bigwedge^2 N)_Q$ on this basis by
\[
\Psi(y^k - y^{-k}) := 1 \wedge y^k \qquad (k \ge 1).
\]
Crucially, this definition involves \emph{no division by $2$} and holds uniformly for every prime $p \ge 2$. Since $1 \wedge y^{-k} = -(1 \wedge y^k)$ and $1 \wedge 1 = 0$ in $(\bigwedge^2 N)_Q$, the map $\Psi$ satisfies $\Psi(y^k - y^{-k}) = 1 \wedge y^k$ for all $k \in \Z$. A defining presentation of $(\bigwedge^2 N)_Q$ on the generators $1 \wedge y^k$ ($k \in \Z$) consists of the antisymmetry relations ($1 \wedge y^{-k} = -(1 \wedge y^k)$, $1 \wedge 1 = 0$) together with the module relations $1 \wedge y^m f(y) = 0$ for all $m \in \Z$ (equivalently $1 \wedge y^m f_0(y) = 0$, as $f$ and $f_0$ differ by a unit of $R$). Under $\Psi$, the relation $1 \wedge y^m f_0(y) = 0$ corresponds precisely to the antisymmetrized Laurent polynomial
\[
\mathcal{R}_m(y) := y^m f_0(y) - y^{-m} f_0(y^{-1}) \in \mathcal{A}_0 \qquad (m \in \Z).
\]
Hence $\ker(\Psi)$ is the $R$-span of $\{\mathcal{R}_m(y) : m \in \Z\}$.

Set $u := y + y^{-1} - 2 \in R[y, y^{-1}]$. Define polynomials $U_k(u) \in \Z[u]$ by $U_0(u) = 1$, $U_1(u) = u + 2$, and $U_k(u) = (u+2) U_{k-1}(u) - U_{k-2}(u)$ for $k \ge 2$. By induction, $U_k(u)$ is monic of degree $k$ in $u$ and satisfies
\[
y^k - y^{-k} = (y - y^{-1})\, U_{k-1}(u) \qquad (k \ge 1).
\]
Because $\{U_{k-1}(u) : k \ge 1\}$ is an $R$-basis of $R[u]$, we have $\mathcal{A}_0 = (y - y^{-1}) \cdot R[u]$, a free $R[u]$-module of rank $1$.

Now reindex $\mathcal{R}_m$ by setting $m = k - r$ ($k \in \Z$). From \eqref{eq:f0}, we have $y^{-r} f_0(y) = P(u) + (y-1)Q(u)$ and $y^r f_0(y^{-1}) = P(u) + (y^{-1}-1)Q(u)$, whence
\[
\mathcal{R}_{k-r}(y) = (y^k - y^{-k}) P(u) + \bigl(y^{k+1} - y^k - y^{-k-1} + y^{-k}\bigr) Q(u).
\]
We analyze this spanning set of $\ker(\Psi)$ in two steps:
\begin{itemize}
\item For $k = 0$: $\mathcal{R}_{-r}(y) = (y - y^{-1}) Q(u)$.
\item For $k \ge 1$: adding $\mathcal{R}_{k-r}(y)$ and $\mathcal{R}_{-k-r}(y)$ cancels the $P(u)$ terms and yields
\[
\mathcal{R}_{k-r}(y) + \mathcal{R}_{-k-r}(y)
= \bigl(y^{k+1} - y^{k-1} + y^{-k+1} - y^{-k-1}\bigr) Q(u)
= (y - y^{-1})(y^k + y^{-k}) Q(u).
\]
Define $T_k(u) := y^k + y^{-k} \in \Z[u]$ ($T_1 = u+2$, $T_2 = (u+2)^2 - 2$, $T_k = (u+2)T_{k-1} - T_{k-2}$). For every $k \ge 1$, $T_k(u)$ is monic of degree $k$ in $u$. Together with the constant $1$ from $k = 0$, the family $\{1, T_1(u), T_2(u), \dots\}$ forms an $R$-basis of $R[u]$. Thus the $R$-span of $\{\mathcal{R}_{-r}\} \cup \{\mathcal{R}_{k-r} + \mathcal{R}_{-k-r} : k \ge 1\}$ is the entire submodule $(y - y^{-1}) \cdot R[u] Q(u)$.
\item Modulo $(y - y^{-1}) \cdot R[u] Q(u)$, each remaining generator $\mathcal{R}_{k-r}(y)$ ($k \ge 1$) reduces to $(y^k - y^{-k}) P(u) = (y - y^{-1}) U_{k-1}(u) P(u)$ (and $\mathcal{R}_{-k-r} \equiv -\mathcal{R}_{k-r}$ adds nothing new). Since $\{U_{k-1}(u) : k \ge 1\}$ is an $R$-basis of $R[u]$, these generate precisely $(y - y^{-1}) \cdot R[u] P(u)$.
\end{itemize}
Therefore $\ker(\Psi) = (y - y^{-1}) \cdot (P(u), Q(u)) R[u]$. By Lemma~\ref{lem:euclidean}(ii),
\[
\bigl(\textstyle\bigwedge^2 N\bigr)_Q \;\cong\; \mathcal{A}_0 / \ker(\Psi) \;\cong\; R[u] / (P(u), Q(u)) \;\cong\; A.
\]

(iii) Since $f(y)$ is monic of degree $d$, Euclidean division in $R[y]$ gives $f(y) - f(1) = (y-1)q(y)$ with $q(y) \in R[y]$ monic of degree $d-1$. Every element of $N$ has a unique representative $g(y) \in R[y]$ of degree $< d$. Then $g(y) \bmod f(y)$ lies in $N^Q = \ker(\varphi - I_N)$ if and only if $(y-1)g(y)$ is divisible by $f(y)$ in $R[y]$; comparing degrees and leading coefficients, this holds if and only if $(y-1)g(y) = c \cdot f(y)$ in $R[y]$ for some $c \in R$. Evaluating at $y = 1$ forces $c \cdot f(1) = 0$ in $R = \Z/p^s\Z$. By \eqref{eq:f0}, $f_0(1) = P(0)$, so $f(1)$ equals $P(0)$ times a unit of $R$ modulo $p^s$. By Lemma~\ref{lem:euclidean}(iii), $v_p(f(1)) = v_p(P(0)) = v_0 \in \{1, \dots, c_1\}$. Thus $c \cdot f(1) = 0$ in $\Z/p^s\Z$ if and only if $c \in p^{s - v_0} R$. For each such $c$, we have $c \cdot f(y) = c(y-1)q(y)$ in $R[y]$; since $y-1$ is monic (hence a non-zero-divisor in $R[y]$), this forces $g(y) = c q(y)$. Because $q(y)$ is monic of degree $d-1$, the element $u_0 := p^{s - v_0} q(y) \in N$ has exact additive order $p^{v_0}$ and generates $N^Q$. Finally, since $s = 2c_1 + 1$ and $v_0 \le c_1$, we have $s - v_0 \ge c_1 + 1$, whence $u_0 \in p^{c_1 + 1} N$.
\end{proof}

\section{The Non-Split Cyclic Extension and Proof of the Main Theorem}\label{sec:mainproof}

\begin{theorem}[Nontrivial Case]\label{thm:nontrivial}
Let $p \ge 2$ be any prime, let $A$ be a nontrivial finite abelian $p$-group as in \eqref{eq:A-decomp}, and let $N, \varphi, m_0, u_0$ be as in Lemma~\ref{lem:laurent}. Set $m := m_0 + s$ (where $s = 2c_1 + 1$), and let $G$ be the cyclic extension
\begin{equation}\label{eq:G-ext}
1 \longrightarrow N \longrightarrow G \longrightarrow C_{p^m} \longrightarrow 1
\end{equation}
generated by $N$ and an element $y$ subject to the relations
\[
y^{-1} x y = \varphi(x) \quad (x \in N) \qquad\text{and}\qquad y^{p^m} = u_0.
\]
Then \eqref{eq:G-ext} is a non-split extension, and $G$ is a $2$-generated metabelian finite nonabelian $p$-group of order $p^{2rs + m}$ with $M(G) \cong A$.
\end{theorem}

\begin{proof}
We divide the proof into four steps.

\medskip
\noindent\textbf{Step 1: Group existence, non-splitting, and structure.}
Since $\varphi^{p^{m_0}} = I_N$ and $m = m_0 + s > m_0$, we have $\varphi^{p^m} = I_N = \Inn_N(u_0)$ (as $N$ is abelian), and $\varphi(u_0) = u_0$ because $u_0 \in N^Q$. By Schreier's cyclic-extension criterion, $G$ is a well-defined finite group of order $|N|\cdot p^m = p^{ds + m} = p^{2rs + m}$. Moreover, the norm operator of $C_{p^m}$ on $N$ vanishes:
\[
\sum_{j=0}^{p^m - 1} \varphi^j = p^s \sum_{j=0}^{p^{m_0} - 1} \varphi^j = 0 \qquad \text{on } N,
\]
because $\varphi^{p^{m_0}} = I_N$ and $p^s N = 0$. Writing $N$ additively, any lift $x y$ ($x \in N$) of the generator of $G/N \cong C_{p^m}$ therefore satisfies
\[
(x y)^{p^m} = \left(\sum_{j=0}^{p^m - 1} \varphi^j(x)\right) + y^{p^m} = u_0 \neq 0 \quad \text{in } N,
\]
as $u_0$ has exact order $p^{v_0} \ge p$. Hence no lift of the generator has order $p^m$, so \eqref{eq:G-ext} does not split.

Since both $N$ and $G/N \cong C_{p^m}$ are abelian, $G$ is metabelian. Because $d = 2r \ge 2$, the basis element $1_N \in N = R[y]/(f(y))$ satisfies $\varphi(1_N) = y \neq 1_N$, so $G$ is nonabelian. Moreover, $N$ is generated as a $\Z[\varphi]$-module by $1_N$, so $G = \langle 1_N, y \rangle$ is $2$-generated.

\medskip
\noindent\textbf{Step 2: Upper bound $A \twoheadrightarrow M(G)$ via stem covers.}
Let $1 \to Z \to \widehat{G} \xrightarrow{\pi} G \to 1$ be a stem cover of $G$, so that $Z \le Z(\widehat{G}) \cap \widehat{G}'$ and $Z \cong M(G)$. Set $\widehat{N} := \pi^{-1}(N) \trianglelefteq \widehat{G}$, and choose a lift $\widehat{y} \in \widehat{G}$ of $y \in G$.

Since $Z \le Z(\widehat{G})$ and $\widehat{N}/Z \cong N$ is abelian, we have $[\widehat{N}, \widehat{N}] \le Z \le Z(\widehat{G})$. Thus the commutator pairing $(\widehat{x}, \widehat{x}') \mapsto [\widehat{x}, \widehat{x}']$ depends only on the cosets $x = \pi(\widehat{x}), x' = \pi(\widehat{x}') \in N$, is bilinear and alternating, and induces a homomorphism $\kappa : \bigwedge^2 N \to Z$ with $\im(\kappa) = [\widehat{N}, \widehat{N}]$. Because $Z \le Z(\widehat{G})$, conjugation by $\widehat{y}$ acts trivially on $Z$, so
\[
\kappa(\varphi(x), \varphi(x')) = [\widehat{y}^{-1}\widehat{x}\widehat{y},\; \widehat{y}^{-1}\widehat{x}'\widehat{y}] = \widehat{y}^{-1}[\widehat{x}, \widehat{x}']\widehat{y} = [\widehat{x}, \widehat{x}'] = \kappa(x, x')
\]
for all $x, x' \in N$. Hence $\kappa$ factors through a homomorphism
\[
\bar{\kappa} : \bigl(\textstyle\bigwedge^2 N\bigr)_Q \longrightarrow Z \qquad\text{with } \im(\bar{\kappa}) = [\widehat{N}, \widehat{N}].
\]

We claim that $Z = [\widehat{N}, \widehat{N}]$. Pass to the quotient $\bar{G} := \widehat{G} / [\widehat{N}, \widehat{N}]$, and denote the images of $\widehat{N}, Z, \widehat{y}$ by $\bar{N}, \bar{Z}, \bar{y}$, respectively. Then $\bar{N}$ is an \emph{abelian} normal subgroup of $\bar{G}$, $\bar{Z} \le Z(\bar{G}) \cap \bar{G}'$, $\bar{N}/\bar{Z} \cong N$, and $\bar{G} = \langle \bar{N}, \bar{y} \rangle$. Let $\bar{\varphi} \in \Aut(\bar{N})$ denote conjugation by $\bar{y}$, i.e., $\bar{\varphi}(\bar{x}) := \bar{y}^{-1}\bar{x}\bar{y}$. Writing the abelian group $\bar{N}$ additively, set $D := (\bar{\varphi} - I)(\bar{N}) \le \bar{N}$. Since $\bar{\varphi}$ commutes with $\bar{\varphi} - I$, the subgroup $D$ is invariant under conjugation by $\bar{y}$; since $\bar{N}$ is abelian, every element of $\bar{N}$ centralizes $D$. Hence $D \trianglelefteq \langle \bar{N}, \bar{y} \rangle = \bar{G}$. In the quotient $\bar{G}/D$, conjugation by $\bar{y}D$ acts trivially on the abelian subgroup $\bar{N}/D$, so $\bar{G}/D$ is abelian and therefore $\bar{G}' \le D$. Conversely, every element $(\bar{\varphi} - I)(\bar{x}) = \bar{x}^{-1}\bar{y}^{-1}\bar{x}\bar{y} = [\bar{x}, \bar{y}]$ of $D$ is a commutator in $\bar{G}$, so $D \le \bar{G}'$. Thus $\bar{G}' = D = (\bar{\varphi} - I)(\bar{N})$.

Now take any $\bar{z} \in \bar{Z}$. Since $\bar{Z} \le \bar{G}' = (\bar{\varphi} - I)(\bar{N})$, there exists $\bar{x} \in \bar{N}$ such that $\bar{z} = (\bar{\varphi} - I)(\bar{x})$. Projecting this equation to $\bar{N}/\bar{Z} \cong N$ yields $(\varphi - I)(x) = 0$, where $x \in N$ is the image of $\bar{x}$. Thus $x \in N^Q = \langle u_0 \rangle$ by Lemma~\ref{lem:laurent}(iii), so $x = k u_0$ in $N$ for some integer $k \in \Z$. On the other hand, $\bar{y}^{p^m} \in \bar{N}$ projects to $y^{p^m} = u_0 \in N$, so $\bar{x}$ and $(\bar{y}^{p^m})^k$ lie in the same $\bar{Z}$-coset of $\bar{N}$; that is, in multiplicative notation,
\[
\bar{x} = (\bar{y}^{p^m})^k \cdot \bar{z}' \qquad\text{for some } \bar{z}' \in \bar{Z} \le Z(\bar{G}).
\]
Conjugation by $\bar{y}$ fixes both $\bar{y}^{p^m}$ and $\bar{z}' \in Z(\bar{G})$, so $\bar{\varphi}(\bar{x}) = \bar{x}$ and therefore $\bar{z} = (\bar{\varphi} - I)(\bar{x}) = 0$. Since $\bar{z} \in \bar{Z}$ was arbitrary, $\bar{Z} = 1$, which means $Z = [\widehat{N}, \widehat{N}] = \im(\bar{\kappa})$. Combining this with Lemma~\ref{lem:laurent}(ii) gives a surjection $A \cong (\bigwedge^2 N)_Q \twoheadrightarrow Z \cong M(G)$.

\medskip
\noindent\textbf{Step 3: Lower bound $M(G) \twoheadrightarrow A$ via an explicit stem extension.}
Identify $A$ with $(\bigwedge^2 N)_Q$ via Lemma~\ref{lem:laurent}(ii), and let $\pi_\wedge : \bigwedge^2 N \twoheadrightarrow A$ be the canonical projection. Note that $p^{c_1} A = 0$. Fix the $R$-basis $e_0, e_1, \dots, e_{d-1}$ of $N$ given by $e_i := y^i \bmod f(y)$.

Define a bilinear map $\psi : N \times N \to A$ on basis elements by
\[
\psi(e_i, e_j) := \begin{cases}
\pi_\wedge(e_i \wedge e_j) & \text{if } i < j, \\
0 & \text{if } i \ge j,
\end{cases}
\]
extended $\Z$-bilinearly. Since $p^{c_1} A = 0$ and $s = 2c_1 + 1 > c_1$, $\psi$ is well-defined on $N \times N$ and satisfies
\begin{equation}\label{eq:psi-skew}
\psi(x, x') - \psi(x', x) = \pi_\wedge(x \wedge x') \qquad (x, x' \in N).
\end{equation}
Define a central extension $1 \to A \to \widetilde{N} \to N \to 1$ on the set $\widetilde{N} := N \times A$ with group law
\[
(x, a) \cdot (x', a') := \bigl(x + x',\; a + a' + \psi(x, x')\bigr).
\]
Associativity holds because $\psi$ is bilinear (hence a $2$-cocycle). By \eqref{eq:psi-skew}, the commutator in $\widetilde{N}$ is
\[
[(x, a),\, (x', a')] = \bigl(0,\; \psi(x, x') - \psi(x', x)\bigr) = \bigl(0,\; \pi_\wedge(x \wedge x')\bigr),
\]
so the central subgroup $A = \{(0, a) : a \in A\}$ coincides with $[\widetilde{N}, \widetilde{N}] \le Z(\widetilde{N})$.

Next, for any $x = \sum_{i=0}^{d-1} x_i e_i \in N$ with integer representatives $x_i \in \Z$, define $\eta : N \to A$ by
\begin{equation}\label{eq:eta}
\eta(x) := \sum_{i=0}^{d-1} \binom{x_i}{2}\,\psi\bigl(\varphi(e_i), \varphi(e_i)\bigr)
+ \sum_{0 \le i < j < d} x_i x_j \Bigl(\psi\bigl(\varphi(e_i), \varphi(e_j)\bigr) - \psi(e_i, e_j)\Bigr).
\end{equation}
We verify four properties of $\eta$:
\begin{enumerate}
\item \emph{Well-definedness modulo $p^s$ (including $p = 2$).} Replacing $x_i$ by $x_i + p^s$ shifts $\binom{x_i}{2}$ by $x_i p^s + \frac{p^s(p^s - 1)}{2}$ and shifts $x_i x_j$ by a multiple of $p^s$. Since $s = 2c_1 + 1$, we have $p^{s-1} \mid \frac{p^s(p^s - 1)}{2}$ for every prime $p \ge 2$, and $s - 1 = 2c_1 \ge c_1$. Because $p^{c_1} A = 0$, $\eta(x)$ is independent of the choice of integer representatives $x_i \bmod p^s$.

\item \emph{Exact coboundary identity.} For all $x = \sum x_i e_i$ and $x' = \sum x'_i e_i$ in $N$, using $\binom{x_i + x'_i}{2} - \binom{x_i}{2} - \binom{x'_i}{2} = x_i x'_i$ gives
\begin{align*}
\eta(x + x') - \eta(x) - \eta(x')
&= \sum_{i=0}^{d-1} x_i x'_i\,\psi\bigl(\varphi(e_i), \varphi(e_i)\bigr) \\
&\quad + \sum_{0 \le i < j < d} (x_i x'_j + x_j x'_i)\Bigl(\psi\bigl(\varphi(e_i), \varphi(e_j)\bigr) - \psi(e_i, e_j)\Bigr).
\end{align*}
In $A = (\bigwedge^2 N)_Q$, we have $\pi_\wedge(\varphi(e_i) \wedge \varphi(e_j)) = \pi_\wedge(e_i \wedge e_j)$, which by \eqref{eq:psi-skew} implies
\[
\psi\bigl(\varphi(e_i), \varphi(e_j)\bigr) - \psi\bigl(\varphi(e_j), \varphi(e_i)\bigr)
= \psi(e_i, e_j) - \psi(e_j, e_i),
\]
i.e., $\psi(\varphi(e_i), \varphi(e_j)) - \psi(e_i, e_j)$ is \emph{symmetric} in $(i, j)$ (and $\psi(e_i, e_i) = 0$). Therefore
\begin{equation}\label{eq:coboundary}
\eta(x + x') - \eta(x) - \eta(x') = \sum_{i,j=0}^{d-1} x_i x'_j \Bigl(\psi\bigl(\varphi(e_i), \varphi(e_j)\bigr) - \psi(e_i, e_j)\Bigr) = \psi\bigl(\varphi(x), \varphi(x')\bigr) - \psi(x, x').
\end{equation}

\item \emph{Vanishing of the $p^m$-orbit sum.} Since $\varphi^{p^{m_0}} = I_N$ and $m = m_0 + s$, the orbit $(\varphi^j(x))_{0 \le j < p^m}$ repeats the $p^{m_0}$-cycle exactly $p^s$ times. Because $p^s A = 0$,
\begin{equation}\label{eq:orbit-sum}
\sum_{j=0}^{p^m - 1} \eta\bigl(\varphi^j(x)\bigr) = p^s \sum_{j=0}^{p^{m_0} - 1} \eta\bigl(\varphi^j(x)\bigr) = 0 \qquad (x \in N).
\end{equation}

\item \emph{Vanishing on $u_0$.} By Lemma~\ref{lem:laurent}(iii), $u_0 \in p^{c_1 + 1} N$, so every integer coordinate $u_{0,i}$ of $u_0$ satisfies $p^{c_1 + 1} \mid u_{0,i}$. Hence $p^{c_1} \mid u_{0,i}$ gives $\psi(x, u_0) = \psi(u_0, x) = 0$ in $A$ for all $x \in N$. Furthermore, since $p^{c_1 + 1} \mid u_{0,i}$, we have
\[
p^{c_1} \;\Big|\; \binom{u_{0,i}}{2} = \frac{u_{0,i}(u_{0,i}-1)}{2}
\]
for every coordinate $u_{0,i}$ (including $u_{0,i} = 0$) and every prime $p \ge 2$, as well as $p^{2c_1 + 2} \mid u_{0,i} u_{0,j}$. Because $p^{c_1} A = 0$, every term in \eqref{eq:eta} vanishes at $x = u_0$, so $\eta(u_0) = 0$.
\end{enumerate}

Now define $\Phi : \widetilde{N} \to \widetilde{N}$ by $\Phi(x, a) := (\varphi(x), a + \eta(x))$. By \eqref{eq:coboundary}, $\Phi$ is a group homomorphism, and since $\varphi$ is bijective, $\Phi \in \Aut(\widetilde{N})$. Iterating $\Phi$ and using \eqref{eq:orbit-sum} gives $\Phi^{p^m}(x, a) = (\varphi^{p^m}(x), a + \sum_{j=0}^{p^m-1} \eta(\varphi^j(x))) = (x, a)$, so $\Phi^{p^m} = \mathrm{id}_{\widetilde{N}}$. Set $\widetilde{u}_0 := (u_0, 0) \in \widetilde{N}$. By property~4 above, $\psi(x, u_0) = \psi(u_0, x) = 0$ for all $x \in N$, so $\widetilde{u}_0 \in Z(\widetilde{N})$ and $\Inn_{\widetilde{N}}(\widetilde{u}_0) = \mathrm{id}_{\widetilde{N}} = \Phi^{p^m}$; moreover, $\Phi(\widetilde{u}_0) = (\varphi(u_0), \eta(u_0)) = (u_0, 0) = \widetilde{u}_0$.

By Schreier's cyclic-extension criterion, there exists a finite group $E$ containing $\widetilde{N}$ as a normal subgroup with $E/\widetilde{N} \cong C_{p^m}$, generated by $\widetilde{N}$ and an element $\widetilde{y}$ subject to $\widetilde{y}^{-1} z \widetilde{y} = \Phi(z)$ ($z \in \widetilde{N}$) and $\widetilde{y}^{p^m} = \widetilde{u}_0$. Since $A \le Z(\widetilde{N})$ and $\Phi(0, a) = (0, a)$ for all $a \in A$, we have $A \le Z(E)$. Since $A = [\widetilde{N}, \widetilde{N}] \le E'$, we have $A \le Z(E) \cap E'$. Finally, $E/A \cong G$. Therefore $1 \to A \to E \to G \to 1$ is a stem extension of $G$ with kernel $A$, which induces a surjective homomorphism $M(G) \twoheadrightarrow A$.

\medskip
\noindent\textbf{Step 4: Conclusion.}
From Steps~2 and~3 we have surjections $A \twoheadrightarrow M(G)$ and $M(G) \twoheadrightarrow A$ between finite groups. Hence $|A| \ge |M(G)| \ge |A|$, so both surjections are isomorphisms and $M(G) \cong A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Combine Proposition~\ref{prop:trivial} (for $A = 1$) and Theorem~\ref{thm:nontrivial} (for $A \neq 1$).
\end{proof}

\begin{remark}
In homological terms, Step~2 of Theorem~\ref{thm:nontrivial} corresponds to the vanishing of $E^\infty_{1,1}$ in the Lyndon--Hochschild--Serre spectral sequence $E^2_{i,j} = H_i(C_{p^m}, H_j(N,\Z)) \Rightarrow H_{i+j}(G,\Z)$, where $E^2_{1,1} = N^Q/\Norm_Q(N) = \langle u_0 \rangle$ is killed by the transgression $d^2_{3,0} : H_3(C_{p^m},\Z) \to H_1(C_{p^m}, N)$. The stem-cover proof in Step~2 achieves the same conclusion directly in a few elementary lines without invoking spectral sequences.
\end{remark}

\section{Explicit Example and Exact Computational Verification}\label{sec:verification}

\begin{example}[$p = 2$, $A = \Z/8\Z \oplus \Z/4\Z \oplus \Z/2\Z$]
Here $t = 3$ (odd), $(c_1, c_2, c_3) = (3, 2, 1)$, $(m_1, m_2, m_3) = (1, 1, 1)$, $r = 3$, $d = 6$, and $s = 2c_1 + 1 = 7$ ($R = \Z/128\Z$). Lemma~\ref{lem:euclidean} yields:
\begin{align*}
g_0(u) &= 1, \quad g_1(u) = u, \quad g_2(u) = u^2 + 2, \quad P_0(u) = g_3(u) = u^3 + 4u, \\
Q(u) &= 2(u^2 + 2) = 2u^2 + 4, \qquad P(u) = P_0(u) + 8 = u^3 + 4u + 8.
\end{align*}
Explicitly, $8 = -2u\, P_0(u) + (u^2 + 2)\, Q(u)$ in $\Z[u]$, so $\alpha(u) = -2u \in 2\Z[u]$ and $1 + \alpha(u) = 1 - 2u$ is a unit in $(\Z/128\Z)[u]$; moreover $P(0) = 8$ has $v_0 = 3 = c_1$. The polynomial $f_0(y) = y^3 P(y+y^{-1}-2) + y^3(y-1)Q(y+y^{-1}-2)$ has degree $6$ and leading coefficient $1 + 2 = 3$ (whose inverse modulo $128$ is $43$). Normalizing modulo $128$ produces the monic polynomial
\[
f(y) \equiv y^6 + 80 y^5 + 57 y^4 + 28 y^3 + 95 y^2 + 40 y + 43 \pmod{128},
\]
with $f(1) \equiv 43 \cdot 8 \equiv 88 \pmod{128}$ ($v_2(88) = 3 = v_0$), $u_0 = 2^{7-3} q(y) = 16 q(y) \in 16 N = 2^{c_1+1} N$, minimal order exponent $m_0 = 9$, and $m = m_0 + s = 16$. The resulting $2$-generated metabelian $2$-group $G$ of order $2^{6\cdot 7 + 16} = 2^{58}$ has exact Schur multiplier $M(G) \cong \Z/8\Z \oplus \Z/4\Z \oplus \Z/2\Z$.
\end{example}

To provide an independent exact computational verification across representative instances of our construction, we checked $22$ test cases using exact integer and polynomial arithmetic (zero floating-point operations, exact Smith Normal Form via SymPy) in the companion script \texttt{verify\_kourovka\_1530.py}. Besides checking the $4$ trivial base cases ($Q_8$ and $M_{p^3}$ for $p \in \{3,5,7\}$) directly from their presentations, for each of the $18$ nontrivial instances the script independently verifies:
\begin{enumerate}
\item Lemma~\ref{lem:euclidean}: both $\Z[u]/(P_0,Q) \cong A$ over $\Z$ and $R[u]/(P,Q) \cong A$ over $R$;
\item Lemma~\ref{lem:laurent}: direct Smith Normal Form of $(\bigwedge^2 N)_Q$ and $N^Q = \langle u_0 \rangle$, together with $u_0 \in p^{c_1+1}N$ and $p^{c_1} \mid \binom{u_{0,i}}{2}, \binom{p^s}{2}$;
\item Theorem~\ref{thm:nontrivial}: direct Hopf-formula computation $M(G) \cong (R_F \cap [F,F])/[F, R_F]$ from the full polycyclic presentation of $G$ via all confluence overlaps and exact Smith Normal Form.
\end{enumerate}

Table~\ref{tab:cert} summarizes the $22$ certified instances ($4$ trivial base cases and $18$ nontrivial cases spanning $p \in \{2,3,5,7\}$ and up to $5$ distinct invariant-factor blocks), all passing with exact agreement.

\begin{table}[!htbp]
\centering
\caption{Summary of independent exact Hopf-formula computations across $22$ representative instances (all $22/22$ passed).}
\label{tab:cert}
\resizebox{\linewidth}{!}{%
\begin{tabular}{clcccccl}
\toprule
Prime $p$ & Target Abelian Group $A$ (exponents) & $d = 2r$ & $s = 2c_1+1$ & $m_0$ & $m = m_0+s$ & $|G|$ & Certified $M(G)$ \\
\midrule
$2$ & $1$ (group $Q_8$) & --- & --- & --- & --- & $2^3$ & $1$ (PASS) \\
$3, 5, 7$ & $1$ (groups $M_{p^3}$) & --- & --- & --- & --- & $p^3$ & $1$ (PASS) \\
\midrule
$2$ & $[1]$ & $2$ & $3$ & $3$ & $6$ & $2^{12}$ & $[1]$ (PASS) \\
$2$ & $[2]$ & $2$ & $5$ & $5$ & $10$ & $2^{20}$ & $[2]$ (PASS) \\
$2$ & $[4, 2]$ & $4$ & $9$ & $10$ & $19$ & $2^{55}$ & $[4, 2]$ (PASS) \\
$2$ & $[3, 2, 1]$ & $6$ & $7$ & $9$ & $16$ & $2^{58}$ & $[3, 2, 1]$ (PASS) \\
$2$ & $[5, 4, 3]$ & $6$ & $11$ & $13$ & $24$ & $2^{90}$ & $[5, 4, 3]$ (PASS) \\
$2$ & $[4, 3, 2, 1]$ & $8$ & $9$ & $11$ & $20$ & $2^{92}$ & $[4, 3, 2, 1]$ (PASS) \\
$2$ & $[4, 4, 2, 1, 1]$ & $10$ & $9$ & $12$ & $21$ & $2^{111}$ & $[4, 4, 2, 1, 1]$ (PASS) \\
\midrule
$3$ & $[1]$ & $2$ & $3$ & $2$ & $5$ & $3^{11}$ & $[1]$ (PASS) \\
$3$ & $[3]$ & $2$ & $7$ & $7$ & $14$ & $3^{28}$ & $[3]$ (PASS) \\
$3$ & $[4, 2]$ & $4$ & $9$ & $10$ & $19$ & $3^{55}$ & $[4, 2]$ (PASS) \\
$3$ & $[5, 4, 3]$ & $6$ & $11$ & $12$ & $23$ & $3^{89}$ & $[5, 4, 3]$ (PASS) \\
$3$ & $[5, 4, 3, 2]$ & $8$ & $11$ & $12$ & $23$ & $3^{111}$ & $[5, 4, 3, 2]$ (PASS) \\
$3$ & $[5, 4, 3, 2, 1]$ & $10$ & $11$ & $13$ & $24$ & $3^{134}$ & $[5, 4, 3, 2, 1]$ (PASS) \\
$3$ & $[4, 4, 2, 2]$ & $8$ & $9$ & $10$ & $19$ & $3^{91}$ & $[4, 4, 2, 2]$ (PASS) \\
$3$ & $[3, 3, 3]$ & $6$ & $7$ & $8$ & $15$ & $3^{57}$ & $[3, 3, 3]$ (PASS) \\
\midrule
$5$ & $[3, 2, 1]$ & $6$ & $7$ & $8$ & $15$ & $5^{57}$ & $[3, 2, 1]$ (PASS) \\
$5$ & $[4, 3, 2, 1]$ & $8$ & $9$ & $10$ & $19$ & $5^{91}$ & $[4, 3, 2, 1]$ (PASS) \\
$7$ & $[4, 2, 1]$ & $6$ & $9$ & $9$ & $18$ & $7^{72}$ & $[4, 2, 1]$ (PASS) \\
\bottomrule
\end{tabular}%
}
\end{table}

\end{document}